\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Zero-area rigidity and \(C^2\)-inextendibility in \(T^2\) symmetry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdfsubject={Mathematical relativity. Preprint v1.4, 16 December 2026},
  pdftitle={Zero-Area Rigidity and C2-Inextendibility of T2-Symmetric Vacuum Spacetimes with Nonzero Twist},
  pdfkeywords={strong cosmic censorship, torus symmetry, vacuum Einstein equations, Killing fields, twist constants}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\allowdisplaybreaks[2]
\begin{document}
\title{Zero-Area Rigidity and \(C^2\)-Inextendibility of\\
\(T^2\)-Symmetric Vacuum Spacetimes with Nonzero Twist}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\small  16 December 2026}
\maketitle
\begin{abstract}
Consider a four-dimensional globally hyperbolic vacuum spacetime with two commuting Killing fields spanning spacelike orbits. Suppose that the orbit area tends to zero at every point of an accessible achronal past boundary graph in a \(C^2\) Lorentzian extension. We show that both twist constants must vanish, even if the squared orbit area has zero differential everywhere on the graph. If the twist pair is nonzero, it defines a linear functional whose kernel fixes the null direction in the limiting orbit plane. In the first proof, a tangential derivative of a mixed inner product then forces the functional to vanish. The second proof computes the transverse trace of the Hessian of the orbit Gram determinant at a single differentiability point. Combining this local obstruction with the global areal foliation and the known future obstruction gives \(C^2\)-inextendibility of the maximal globally hyperbolic development of smooth periodic \(T^2\)-symmetric vacuum data on \(T^3\) with nonzero twist, except in the flat Kasner case. The extension need not preserve the symmetry.
\end{abstract}
\noindent\textbf{Keywords:} Strong cosmic censorship, vacuum Einstein equations, torus symmetry, twist constants, Cauchy horizons.

\noindent\textbf{2020 Mathematics Subject Classification:} 83C75, 83C05, 53C50.

\section{Introduction}
A vanishing orbit area can have two different geometric causes. The Killing fields may become linearly dependent, or they may remain independent and span a null plane. In the first case both twist contractions vanish immediately, provided the fields and their first derivatives have finite limits. In the second case the null line can, in principle, vary from point to point. The question is whether such variation is compatible with the conservation of a nonzero twist pair on the vacuum side.

We consider the vacuum Einstein equations with zero cosmological constant. In the periodic setting the local obstruction at zero area gives the following global result.

\begin{theorem}\label{thm:main}
Let \((M,g)\) be the maximal globally hyperbolic development of smooth \(T^2\)-symmetric vacuum initial data on \(T^3\) with spacelike two-torus orbits in the periodic setting of \cite{bcim,iw}. Assume that at least one twist constant is nonzero and that the development is not flat Kasner. Then \((M,g)\) admits no proper \(C^2\) Lorentzian extension.
\end{theorem}

Theorem~\ref{thm:main} concerns the \(C^2\) formulation of strong cosmic censorship in this class. It requires no genericity assumption on the data. We allow the metric outside the original spacetime to break the torus symmetry and to violate the vacuum equations. The regularity and accessibility conventions are given in Section~\ref{sec:boundary}.

\paragraph{Earlier results.}
Berger, Chru\'sciel, Isenberg and Moncrief established global areal foliations \cite{bcim}. Isenberg and Weaver identified the full area range in the nonzero-twist case \cite[Theorem~1]{iw}. Dafermos and Rendall proved future inextendibility for expanding torus-symmetric models, including vacuum \cite{dafermosrendall-expansion}. Thus the issue here is the end where the area decreases to zero. The twist-free Gowdy problem has a different structure. Ringstr\"om proved strong cosmic censorship for generic \(T^3\)-Gowdy data \cite{gowdy}. For the wider context of the nonzero-twist problem see \cite{ringstrombkl}. Smulevici's analysis with positive cosmological constant includes a vacuum result when the area stays positive at the past boundary \cite{smulevici-scc}.

\paragraph{Zero-area horizons.}
Dafermos and Rendall studied zero-area horizons in the Einstein--Vlasov system \cite{dafermosrendall-scc}. Their Section~5, equation~(20), gives
\[
 \Ric(K,K)=-2g(\nabla_{E_2}K,E_1)^2
\]
on the regular rank-two portion in their notation. Their Proposition~6.2 explicitly considers the vacuum case. In particular, the vanishing of this transverse coefficient at a regular vacuum point is already in that work. On the degenerate portion their equation~(19) gives an inequality for the wave operator of the squared norm of a Killing field. The corresponding Ricci inequality is compatible with vacuum and, by itself, does not force the transverse coefficient to vanish.

\paragraph{The critical set.}
Our local result, Theorem~\ref{thm:zero-area-twist-rigidity}, covers an achronal Lipschitz graph even when every point is critical for the squared area. Both proofs begin with the same boundary data. Killing transport gives one-sided limits of the fields and their first derivatives. The interior flows then show that the limiting fields are tangent wherever the graph is differentiable.

The first proof builds on the uniqueness of the zero-twist combination up to scale used by Dafermos and Rendall \cite[Proposition~6.2]{dafermosrendall-scc}. We identify this combination at every differentiability point, without approaching it through regular points. Continuity then fixes a single null combination along the entire graph. Differentiating its inner product with a second generator detects the remaining twist.

The alternative proof works at one point. Although the squared norm of a fixed Killing combination may vary along the graph, the full Gram determinant vanishes there. The mixed entry contributes a negative square to its transverse Hessian trace. At a critical point the tangent plane alone suffices to evaluate this trace. Section~\ref{sec:global} applies the resulting obstruction to the two ends of the areal foliation.

\section{Orbit geometry and extension boundaries}
Carter \cite[Theorem~1]{carter} related null orbits of orthogonally transitive Abelian groups to Killing horizons. Here orthogonal transitivity would force both twists to vanish by Frobenius' theorem. We therefore cannot assume it in the boundary argument.

We use signature \((-+++)\) and \(\Box=\tr_g\nabla^2\). Our curvature convention is
\(
 [\nabla_i,\nabla_j]V^k=R^k{}_{\ell ij}V^\ell
\)
in coordinates, with \(\Ric_{\ell j}=R^i{}_{\ell ij}\).
In the original spacetime fix commuting generators \(X,Y\) with spacelike orbits, normalized so that their orbit area density is \(R\). With a local choice of volume form set
\begin{equation}\label{eq:boundary-gram-twist}
 F=g(X,X)g(Y,Y)-g(X,Y)^2=R^2,\qquad
 \tau_V=\varepsilon_{\mu\nu\rho\sigma}X^\mu Y^\nu\nabla^\rho V^\sigma
 \quad(V=X,Y).
\end{equation}
The twists are constant in vacuum \cite{bcim,iw}. Indeed, for a Killing field \(V\) the twist one-form \(\omega_V=*(V^\flat\wedge\dd V^\flat)\) is closed in vacuum by the Killing curvature identity. The other generator \(U\) preserves \(\omega_V\) by commutation. Cartan's formula gives \(\dd(\iota_U\omega_V)=0\), and these contractions agree with the twists up to sign. If \((K,Z)^t=P(X,Y)^t\) for a constant real invertible matrix \(P\), the new twist column equals \((\det P)P(\tau_X,\tau_Y)^t\), and the new determinant equals \((\det P)^2 F\). The local change of basis need not preserve the period lattice.

\subsection{Accessible boundaries and one-sided derivatives}\label{sec:boundary}
A $C^2$ extension means a smooth isometric embedding as a proper open subset of a connected Hausdorff Lorentzian manifold of the same dimension with a nondegenerate $C^2$ metric. We identify the spacetime with its image. The boundary is the topological boundary of this image. A past (respectively future) boundary point is a point outside \(M\) reached by a smooth timelike curve in the extension, timelike also at its endpoint, with its open initial segment in the original spacetime and past (respectively future) directed there. No Killing symmetry, vacuum equation, or global hyperbolicity is required of the extension itself.

\begin{lemma}[Killing jets on a boundary chart]\label{lem:boundary-killing-jets}
Let a smooth time-oriented globally hyperbolic spacetime have a \(C^2\) extension and an accessible past boundary point. For any fixed Cauchy hypersurface \(\Sigma\), there is a chart about the point with a Lipschitz graph \(\mathcal S=\{t=f(z)\}\) achronal in the chart. Within that chart,
\[
 \{t>f(z)\}\subset I^-(\Sigma,M),\qquad
 \mathcal S\subset\partial^- M .
\]
The vector \(\partial_t\) is timelike and future directed on the indicated collar. Any smooth Killing field defined on that open collar has, after shrinking the chart, a \(C^2\) extension across the graph agreeing with the field on the collar. Its Killing equation and second-derivative curvature identity hold on the graph. The future statement follows by time reversal.
\end{lemma}
\begin{proof}
Use \cite[Definition~2.2 and Proposition~2.3, (2.4)--(2.5)]{sbierski-boundary} with time reversed, see also \cite[Proposition~2.2]{sbierski-original}. The extension metric is continuous, the endpoint is timelike-accessible in the sense of that definition, and \(\Sigma\) is fixed before choosing the chart. Take the chart distortion small enough for vertical lines to be timelike and take the time-reversed version of \cite[Remark~2.6(2)]{sbierski-boundary} to align the central vertical with the accessing curve. Then \(\partial_t\) is future directed there and hence on the whole connected interior collar. The graph need not exhaust the topological boundary.

For the field assertion we detail the transport argument of \cite[Section~2]{dafermosrendall-expansion}. Shrink the base to a ball with compact closure and take \(t_1>\sup f\) inside the chart. For covariant components, the Killing identity and its contraction read
\[
 \nabla_i\nabla_j V_k=R_{kji\ell}V^\ell,\qquad
 \nabla^i\nabla_i V_k=-\Ric_{k\ell}V^\ell .
\]
Thus with \(U=(V_k,\partial_j V_k)_{j,k}\), listing each field component once, the coordinate identities take the form
\[
 \partial_i\partial_j V_k=C_{ijk}(t,z)U,\qquad
 \partial_t U=B(t,z)U .
\]
The coefficient arrays depend on the metric, its inverse and its derivatives through order two, hence are continuous across the graph. Solve only the second system on a compact rectangular box containing the graph patch with data \(U(t_1,z)\). Uniqueness gives agreement on \(f(z)<t\le t_1\). Continuous dependence gives a jointly continuous array up to the graph. The first system gives continuous limits for every second partial derivative. No differentiation of an ODE solution with respect to a parameter of merely continuous coefficients is involved. Below the graph the array need not consist of derivatives of its field components.

\paragraph{Compatibility of the one-sided data.}
For a scalar coordinate component write \(J,P,H\) for the limits of its value, gradient and matrix of second partials. We check the Whitney conditions on a smaller compact closed epigraph whose upper face lies strictly below \(t_1\). For \(p=(t,z),q=(s,w)\), put \(d=|q-p|>0\) and let \(D\) be a Lipschitz constant for \(f\). Join the two points vertically and horizontally via height \(\max(t,s)+(D+1)d\). For sufficiently small \(d\) this path lies in the larger collar except possibly at its endpoints, has length at most \(C d\) and stays within \(C d\) of \(p\). The base ball is convex. Continuity permits integration up to its endpoints.

For the first proof of Theorem~\ref{thm:zero-area-twist-rigidity} we need only the following fact. If a scalar \(J\) with continuous one-sided first partials is constant on the graph, its limiting differential annihilates each tangent vector at a differentiability point. Indeed, integrating the first partials on the same path gives \(J(q)-J(p)=P(p)\cdot(q-p)+o(d)\); take \(q=p+\lambda W+o(\lambda)\) on the graph.

Let \(\omega\) be a common modulus of continuity for \(H\) on the larger compact patch. For every point \(y\) along the path, integration from \(p\) to \(y\) gives
\[
 |P(y)-P(p)-H(p)(y-p)|\le C d\,\omega(Cd).
\]
Integrating this estimate along the same path, using the symmetry of \(H(p)\), gives
\[
 \left|J(q)-J(p)-P(p)\cdot(q-p)
       -\tfrac12(q-p)^tH(p)(q-p)\right|
 \le C^2d^2\,\omega(Cd).
\]
These estimates and continuity of \(H\) are precisely the order-two Whitney conditions. Apply \cite{whitney-extension} componentwise and raise the index with the extended metric. Restricting to a smaller open chart gives agreement throughout its interior collar. The Killing equation, its curvature identity, commutation of any two such fields and the vacuum Ricci equation, when valid on the interior side, pass to the graph by continuity. They are not imposed on the other side.
\end{proof}

\section{Rigidity at zero area}
Write \(F\) for the squared orbit area defined in \eqref{eq:boundary-gram-twist}. We require only a limit along each vertical line in a boundary chart. No uniform decay rate is assumed.

\begin{theorem}[Zero-area boundary twist rigidity]\label{thm:zero-area-twist-rigidity}
In a four-dimensional past boundary chart as in Lemma~\ref{lem:boundary-killing-jets}, assume that the interior collar is Ricci flat and admits two commuting Killing fields \(X,Y\) with positive definite orbit Gram matrix. If
\[
 \lim_{t\downarrow f(z)} F(t,z)=0 \qquad\text{for every base point } z,
\]
then both twist constants vanish. This holds even when \(\dd F=0\) everywhere on the boundary graph.
\end{theorem}
\begin{proof}
Assume the twist pair is nonzero. The vacuum identities of Section~2 make the twists constant on the connected collar. We use the one-sided limits supplied by Lemma~\ref{lem:boundary-killing-jets}. By continuity, the vertical limits give \(F|_{\mathcal S}=0\), and both twist contractions on the graph have their constant interior values (fix the orientation locally). Nonzero twist implies $X\wedge Y\ne0$ at every graph point, since otherwise both contractions in \eqref{eq:boundary-gram-twist} vanish. The limiting Gram matrix is positive semidefinite and has determinant zero. An independent two-plane in a Lorentzian four-space cannot be totally null, so its Gram matrix has rank one and its radical is a null line.

\paragraph{Tangency from the interior.} Fix a graph point \(p=(f(z),z)\) and \(V=X\) or \(Y\). For \(h>0\) small start at \(p_h=p+h^2\partial_t\) in chart coordinates and flow for times \(\pm h\). The field is bounded on a smaller closed collar. Thus a trajectory starting sufficiently near \(p\) cannot leave through the sides or top in this time. If the trajectory stopped at the graph in finite time, bounded speed would give a limit there. This is impossible because \(F\) stays equal to \(F(p_h)>0\). An interior limit permits continuation. Consequently both endpoints exist. By continuity of the field up to the graph they are
\[
 p_h+\int_0^{\pm h}V(\gamma_h(s))\,\dd s
     =p\pm h V(p)+o(h).
\]
At a differentiability point of \(f\), substitution into the epigraph inequality gives \(\pm(V^t-Df\,V^z)\ge0\) for both choices of sign. Hence \(V(p)\) is tangent. This argument requires no flow outside the original side and no uniqueness theorem for a flow on the graph.

At a differentiability point the tangent plane contains both fields. It contains no timelike vector, since otherwise nearby graph points in that direction would be joined by a timelike coordinate segment, contradicting local achronality. A null vector in a nonnegative plane is orthogonal to the whole plane, by testing its sum with small multiples of any tangent vector. Hence the null line of the orbit plane is the radical of the tangent three-plane.

Fix any differentiability point $p$ (such points exist by Rademacher's theorem). Use constant linear combinations $K,Z$ of $X,Y$ so that $K(p)$ spans the radical and $Z(p)$ is unit spacelike. Rescale and complete to a null frame $(K,L,E_1,E_2)$ at $p$, with $E_1=Z(p)$, $g(K,L)=-1$, and $E_1,E_2$ orthonormal and orthogonal to $K,L$. The tangent space of the graph is spanned by $K,E_1,E_2$. In this basis put
\[
 h=g(K,K),\qquad b=g(K,Z),\qquad c=g(Z,Z),\qquad F_*=hc-b^2.
\]
Here $F_*$ is a positive constant times the original $F$. At $p$, $h=b=0$, $c=1$, and $\dd F_*=\dd h$. Because $F_*$ vanishes on the graph and the graph is differentiable at $p$, its differential annihilates the tangent space. The annihilator is spanned by \(K^\flat\), and \(\dd h(W)=-2g(\nabla_KK,W)\) by skew-adjointness. Thus, for some real $\chi$,
\begin{equation}\label{eq:boundary-surface-gravity}
 \dd F_*=\dd h=-2\chi K^\flat,\qquad \nabla_KK=\chi K\quad\text{at }p.
\end{equation}
No assumption is made that $\chi$ is nonzero or that $K$ remains null in a neighborhood of $p$ on the graph.

Choose orientation for the computation so that \(\varepsilon(K,L,E_1,E_2)=1\). Set \(D_{ij}=g(\nabla_{e_i}V,e_j)\), where \((e_0,e_1,e_2,e_3)=(K,L,E_1,E_2)\). Then \(D_{ij}=-D_{ji}\). The inverse metric has \(g^{01}=g^{10}=-1\) and \(g^{22}=g^{33}=1\) as its only nonzero entries. Thus \(D^{13}=-D_{03}\) and \(D^{31}=D_{03}\). Since \(Z(p)=e_2\),
\[
 \tau'_V=\varepsilon_{0213}D^{13}+\varepsilon_{0231}D^{31}
         =2D_{03}=2g(\nabla_K V,E_2).
\]
For either orientation this gives
\begin{equation}\label{eq:boundary-two-twists}
 \left|\varepsilon_{\mu\nu\rho\sigma}K^\mu Z^\nu\nabla^\rho V^\sigma\right|
 =2|g(\nabla_K V,E_2)|,\qquad V=K,Z.
\end{equation}

\paragraph{The same kernel at all differentiability points.}
Keep the ordered pair \(X,Y\) fixed in the definition of the linear functional
\[
 \ell(\alpha,\beta)=\alpha\tau_X+\beta\tau_Y .
\]
Its coefficients are constant on the collar. At the point just considered let \(K=\alpha X+\beta Y\). By \eqref{eq:boundary-surface-gravity} and \eqref{eq:boundary-two-twists}, the twist \(\tau'_K\) in the adapted basis vanishes. Since \(\tau'_K=(\det P)\ell(\alpha,\beta)\) with \(\det P\ne0\), the one-dimensional preimage of the radical under the injective map \((s,t)\mapsto sX(p)+tY(p)\) is exactly \(\ker\ell\) under our nonzero-pair assumption. This holds at \emph{each} differentiability point, including points where \(\chi=0\). A change of orientation leaves this kernel unchanged.

Now choose a single nonzero vector in \(\ker\ell\), denote its field by \(K_0\), and take a fixed independent combination \(Z_0\). The two continuous functions
\[
 g(K_0,X),\qquad g(K_0,Y)
\]
vanish at the differentiability points, which are dense because their base set has full measure. They therefore vanish on the whole graph. In particular \(b_0=g(K_0,Z_0)=0\) there. At a differentiability point normalize \(Z_0\) by a constant factor to unit length; it is spacelike because its coefficient vector is outside the radical. Use \(K_0,Z_0\) for the frame at this point. The first-order observation in Lemma~\ref{lem:boundary-killing-jets} and the commuting Killing equations give
\[
 0=E_2(b_0)=2g(\nabla_{E_2}K_0,Z_0)
           =-2g(\nabla_{K_0}Z_0,E_2).
\]
Indeed the two terms in the derivative of \(b_0\) agree by skew-adjointness and commutation. Equation~\eqref{eq:boundary-two-twists} now gives zero for the twist of \(Z_0\), while \(K_0\) already belongs to the kernel. The transformed twist pair would therefore be zero, contradicting the nonzero original pair and the invertible transformation law.
\end{proof}

\begin{remark}[Regularity used by the first proof]
Only the one-sided limits of the fields and their first derivatives, the first-order graph estimate and the interior identities were used after transport. In particular Whitney extension and the vacuum wave equation at the graph can be omitted in this proof. The ambient \(C^2\) assumption is still used to obtain those limits. This argument alone gives no conclusion for arbitrary \(C^1\) extensions.
\end{remark}

\Needspace{7\baselineskip}
\begin{proof}[Alternative proof of Theorem~\ref{thm:zero-area-twist-rigidity} by the determinant]
Repeat the argument through \eqref{eq:boundary-two-twists} at just one differentiability point. Use the full second jets from Lemma~\ref{lem:boundary-killing-jets}. We keep \(K,Z\) fixed by the choice at that point and make no use of a common kernel on the graph.

\paragraph{The determinant Hessian identity.}
Set $a=g(\nabla_{E_2}K,E_1)$ at $p$. By the Killing equation $A:W\mapsto\nabla_WK$ is skew-adjoint. Hence $AK=\chi K$, $g(AL,K)=\chi$, and $AE_i$ is orthogonal to $K$. The screen components of $AE_1,AE_2$ are $-aE_2,aE_1$, respectively. More explicitly, for some \(u,v\in\R\),
\[
 AL=-\chi L+uE_1+vE_2,\qquad
 AE_1=uK-aE_2,\qquad AE_2=vK+aE_1 .
\]
Here \(g(AL,L)=0\) removes the \(K\)-component of \(AL\). Consequently
\[
 g(\nabla K,\nabla K)=-2g(AK,AL)+|AE_1|^2+|AE_2|^2=-2\chi^2+2a^2 .
\]
The Killing wave identity $\Box h=-2\Ric(K,K)+2g(\nabla K,\nabla K)$ and vacuum give $\Box h=-4\chi^2+4a^2$. All three Gram entries are invariant under $K,Z$. Using their commutation and Killing equations gives
\[
 W(b)=g(\nabla_WK,Z)-g(\nabla_K Z,W)=2g(\nabla_WK,Z),\quad K(b)=Z(b)=0,\quad E_2(b)=2a .
\]
The component \(L(b)\) need not vanish, but its only contribution to the squared differential is \(-2K(b)L(b)=0\). Thus $g^{-1}(\dd b,\dd b)=4a^2$ and $g^{-1}(\dd h,\dd c)=-2\chi K(c)=0$. The product rule for $F_*$ yields, at $p$,
\begin{equation}\label{eq:boundary-box-gram}
 \Box F_*=c\Box h+h\Box c+2g^{-1}(\dd h,\dd c)-2b\Box b-2g^{-1}(\dd b,\dd b)
 =-4\chi^2-4a^2 .
\end{equation}
Moreover \(K(F_*)=0\) in the open collar. Its full differential vanishes there, hence on the graph by the continuous second jets. This allows differentiation in the transverse direction \(L\), which would not follow just from vanishing on the graph. Since \(g(AL,K)=\chi\),
\[
 \nabla^2 F_*(L,K)=-\dd F_*(\nabla_L K)=2\chi^2 .
\]
Since the trace in our null frame is $-2\nabla^2 F_*(L,K)+\sum_i\nabla^2 F_*(E_i,E_i)$, we obtain the key relation
\begin{equation}\label{eq:boundary-screen-hessian}
 \boxed{\quad \nabla^2 F_*(E_1,E_1)+\nabla^2 F_*(E_2,E_2)=-4a^2 .\quad}
\end{equation}
In particular, retaining the term \(-2|\dd b|_g^2\) changes the coefficient of \(a^2\) from \(+4\) to \(-4\). This computation does not differentiate a frame along a nonsmooth horizon; it is an identity of ambient jets at one point. Without vacuum, the right side would include $-2\Ric(K,K)$.

\paragraph{Degenerate boundary: $\dd F_*(p)=0$.}
For any vector $W$ in the differentiable tangent space of the graph, there are graph points $q(t)=p+tW+o(t)$ in chart coordinates. Indeed, writing \(W=(Df(z)v,v)\) in the graph chart, take \(q(t)=(f(z+tv),z+tv)\). Apply the second-order Taylor expansion of $F_*$ at $p$ to these points. We have \(F_*(q(t))=F_*(p)=0\) and \(\dd F_*(p)=0\). In particular the first-order error in \(q(t)\) contributes only \(o(t^2)\) to the quadratic term, so
\[
 0=\tfrac12t^2\nabla^2 F_*(W,W)+o(t^2).
\]
Here the ordinary and covariant Hessians agree at a critical point. Thus the Hessian vanishes on every tangent square. In particular the left side of \eqref{eq:boundary-screen-hessian} is zero and $a=0$. The reason to use the determinant in this proof is that it vanishes identically on the graph even if the null line in the orbit plane changes with position. Neither a differentiable null generator field along the graph nor nondegeneracy of the horizon is required.

One-sided positivity gives another way to see that the trace cannot be negative. If \(W=(w_0,w)\) satisfies \(w_0>Df(z)w\), the straight ray \(p+tW\) lies in the collar for small positive \(t\). At a critical point Taylor's formula and \(F_*>0\) give \(\nabla^2 F_*(W,W)\ge0\). Evenness and continuity extend this inequality to all \(W\), so \eqref{eq:boundary-screen-hessian} already forces \(a=0\).

\paragraph{Nondegenerate boundary: $\dd F_*(p)\ne0$.}
The vertical derivative of $F_*$ is nonzero because the normal covector is null and the vertical direction timelike. The implicit function theorem shows that the graph coincides locally with the $C^2$ level hypersurface $F_*=0$. The uniqueness of the implicit graph applies because the continuous function \(f\) solves the same level equation. All its tangent planes are null by the same interior tangency and Gram argument above. The normal is the radical of the orbit plane, which may vary along the graph.

The field $Z$ is tangent there. Since $K(c)=0$, the Killing equation for $Z$ gives $g(K,\nabla_Z Z)=-K(c)/2=0$ at $p$. Because $F_*$ vanishes on the graph, $\nabla^2 F_*(Z,Z)=-\dd F_*(\nabla_ZZ)=0$ at $p$. Choose a local $C^1$ vector field $E$ orthogonal to both $K$ and $Z$, with $E(p)=E_2$. The map \(W\mapsto(g(K,W),g(Z,W))\) has rank two near \(p\) by independence and ambient nondegeneracy. Its kernel is a subbundle even where the orbit Gram matrix is singular. A local section through \(E_2\) therefore exists without inverting that matrix. On the graph, $E$ is tangent, since it is orthogonal to the radical normal. Thus \(E(F_*)=0\) along the graph, and differentiation tangentially gives $\nabla^2 F_*(E,E)=-\dd F_*(\nabla_E E)$ there. At $p$ the right side vanishes since $g(K,\nabla_E E)=E(g(K,E))-g(\nabla_EK,E)=0$ by the choice of $E$ and the Killing equation. Again the left side of \eqref{eq:boundary-screen-hessian} vanishes, giving $a=0$.

At this regular point the calculation before imposing vacuum would give precisely the Ricci identity of \cite[Eq.~(20)]{dafermosrendall-scc}. The critical-point argument above uses no regular points nearby.

In either case \(a=0\). By \eqref{eq:boundary-surface-gravity} and \eqref{eq:boundary-two-twists} the twist of \(K\) is zero. Commutation gives \(g(\nabla_K Z,E_2)=g(\nabla_ZK,E_2)=-a=0\), so the twist of \(Z\) vanishes as well. The invertible change of basis gives the contradiction at this single point.
\end{proof}

\begin{remark}[Why the mixed entry matters]
At a critical point use a graph curve to first order, \(q(t)=p+tE_2+o(t)\). Along the graph \(h=b^2/c\). Hence \(h(q(t))=4a^2t^2+o(t^2)\), so the norm alone gives
\(\nabla^2h(E_2,E_2)=8a^2\), which need not vanish from tangency alone. The subtraction of \(b^2\) removes exactly this contribution. The zero trace of the determinant then tests the vacuum identity \eqref{eq:boundary-screen-hessian}.
\end{remark}

\begin{example}[A rotating null direction without conserved twists]
In local coordinates \((u,v,z,x)\), take
\[
 g=\dd u\otimes\dd v+\dd v\otimes\dd u
     +(\dd z+x\,\dd v)^2+\dd x^2+u^2\dd v^2,\qquad
 X=\partial_v,\quad Y=\partial_z .
\]
The determinant of the metric is \(-1\), and \(F=u^2\). The graph \(u=0\) is null and locally achronal: \(\dd u\) is nonzero and causal since \(g^{-1}(\dd u,\dd u)=-u^2\), so \(u\) is strictly monotone on oriented timelike curves. The orbit plane is spacelike for \(u>0\). On the graph its radical is spanned by \(X-xY\), which varies in coefficient space. In coordinate orientation,
\[
 \dd X^\flat=2u\,\dd u\wedge\dd v+2x\,\dd x\wedge\dd v+\dd x\wedge\dd z,
 \qquad \dd Y^\flat=\dd x\wedge\dd v .
\]
Substitution in \eqref{eq:boundary-gram-twist} gives \((\tau_X,\tau_Y)=(-x,-1)\). Thus even an everywhere critical smooth null graph allows rotation when the twist pair is not conserved. This metric is not vacuum.
\end{example}

\begin{example}[Why achronality matters]
Consider Minkowski space with coordinates \((u,v,z,x)\) and metric
\(-\dd u^2+\dd v^2+\dd z^2+\dd x^2\). The commuting Killing fields
\(X=v\partial_u+u\partial_v+\partial_z\) and \(Y=\partial_x\) have
\[
 F=1+u^2-v^2,\qquad |\tau_X|=2,\qquad \tau_Y=0 .
\]
Indeed \(\dd X^\flat=2\dd u\wedge\dd v\), and only the translation component of \(X\) contributes to its twist. The orbit plane is spacelike on \(F>0\). Yet \(g^{-1}(\dd F,\dd F)=4\) on \(F=0\), so the zero set is timelike. Locally it contains timelike segments. This is a vacuum example with conserved nonzero twist and a smooth zero-area locus, but that locus cannot serve as the achronal graph in Lemma~\ref{lem:boundary-killing-jets}.
\end{example}

\Needspace{9\baselineskip}
\section{From the local obstruction to the global theorem}\label{sec:global}
Orient time so that \(R\) increases to the future. We first use only the past part of the areal foliation.

\begin{corollary}[Past $C^2$ inextendibility at zero area]\label{cor:zero-area-inextendible}
Let a smooth globally hyperbolic periodic \(T^2\)-symmetric vacuum development have nonzero twist. Suppose a compact Cauchy hypersurface \(\Sigma=\{R=R_1\}\) has \(I^-(\Sigma,M)\) covered by the areal product \((0,R_1)\times T^3\), with \(R\) strictly increasing on future timelike curves there. Then no \(C^2\) extension has a past boundary point.
\end{corollary}
\begin{proof}
Suppose there is a past boundary point, and fix this particular \(\Sigma\) when applying Lemma \ref{lem:boundary-killing-jets}. The entire upper collar lies in \(I^-(\Sigma,M)\), so the past areal coordinates are available on it. Each graph point is approached by a vertical past-directed timelike curve lying in the original collar. Along it $R$ decreases. If its limit were strictly positive, the curve would eventually remain in a compact areal slab \([R_0,R_2]\times T^3\) with \(0<R_0<R_2<R_1\). The image of this slab is compact, hence closed in the Hausdorff extension, so the boundary endpoint would be an interior spacetime point. This contradiction proves $R\to0$ along every such vertical curve. The extended Killing fields from Lemma \ref{lem:boundary-killing-jets} show that their Gram determinant has a continuous extension, equal to zero at every graph point. Its original Gram matrix is positive definite and its nonzero twist pair is conserved in vacuum. Theorem \ref{thm:zero-area-twist-rigidity} now excludes the graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \cite{bcim} and \cite[Theorem~1]{iw}, the areal coordinates cover \(M\) with \(R\in(0,\infty)\). The exclusion of flat Kasner is used here. The areal metric \cite[Eq.~(1)]{iw} has timelike \(\nabla R\), zero shift in the areal time direction and positive definite spatial metric. To verify that each level is Cauchy, write \(g=-N^2\dd R^2+h_R\). On any compact slab \([\alpha,\beta]\times T^3\), \(0<\alpha<\beta<\infty\), the lapse is bounded and \(h_R\ge c\,h_0\) for a fixed Riemannian metric \(h_0\) and \(c>0\). For any locally Lipschitz future causal parametrization the cone inequality gives \(|\dot x|_{h_0}\le c^{-1/2}N\dot R\) almost everywhere. Integration between two parameters bounds spatial distance by \(c^{-1/2}(\sup N)|\Delta R|\), without any assumption on the regularity of the inverse parametrization. A finite positive endpoint of the curve's \(R\)-range would give a spatial limit and hence an endpoint in \(M\), allowing causal continuation. Thus every inextendible causal curve crosses each level exactly once.

The vertical timelike lines and monotonicity give \(I^-(\{R=R_1\},M)=\{R<R_1\}\). Corollary~\ref{cor:zero-area-inextendible} excludes an accessible past boundary.

For completeness we recall the expanding-direction argument of \cite{dafermosrendall-expansion}. In a future boundary chart a vertical future timelike segment must have \(R\to\infty\). Otherwise its tail is contained in a compact areal slab and cannot end outside \(M\). Lemma~\ref{lem:boundary-killing-jets} gives finite limits of all the Gram entries, contradicting \(F=R^2\to\infty\).

Finally, the nonempty proper open image has nonempty boundary by connectedness. Let \(p\) be any topological boundary point of the image in a proper extension. In a small convex coordinate box fix a local time orientation and a point \(q\) a short timelike coordinate step to the future of \(p\). For any interior point \(r\) sufficiently close to \(p\), the straight segments from \(p\) and \(r\) to \(q\) are timelike throughout by openness. If \(q\) is outside the image, use the segment from \(r\) to \(q\). Otherwise use the segment from \(q\) to \(p\). Stop at the first exit from the open image. This gives a smooth segment timelike even at its endpoint, whose interior portion has a fixed time direction in \(M\). It yields one of the two excluded boundary points, regardless of time orientability outside \(M\).
\end{proof}

\begin{example}[Two choices of symmetry on flat Kasner]\label{ex:flat}
The exception in \cite[Theorem~1]{iw} can be seen directly on \((0,\infty)\times T^3\) with unit-period coordinates \((\theta,y,z)\) and
\[
 g=-\dd t^2+t^2\dd\theta^2+\dd y^2+\dd z^2 .
\]
For \(X=\partial_\theta+\partial_y,\ Y=\partial_z\), the Gram determinant is \(1+t^2\). Since \(\dd X^\flat=2t\,\dd t\wedge\dd\theta\) and the volume density is \(t\), \(|\tau_X|=2\) while \(\tau_Y=0\). The limiting area is positive. For \(X=\partial_\theta,\ Y=\partial_z\) the determinant is \(t^2\), but both twists vanish. In either description \(u=t^2,\ v=\theta+\log t\pmod{1}\) gives
\[
 g=-\tfrac12(\dd u\otimes\dd v+\dd v\otimes\dd u)
    +u\,\dd v^2+\dd y^2+\dd z^2 ,
\]
a smooth nondegenerate metric across \(u=0\). Thus neither zero limiting area nor nonzero twist alone suffices for the local obstruction.
\end{example}

\paragraph{Scope of the result.}
Example~\ref{ex:flat} shows where the flat Kasner exception enters the area argument. The proof of Theorem~\ref{thm:main} gives no obstruction at the level of a merely continuous metric and makes no assertion about curvature blow-up along individual geodesics or oscillations of the Kasner exponents.

\Needspace{18\baselineskip}
\section*{Related work by the author}
The companion preprint \emph{Sobolev Inextendibility and Connection Concentration in \(T^2\)-Symmetric Vacuum Spacetimes} treats continuous metrics with weak first derivatives. Its global obstruction includes the \(C^2\) case. The two classical proofs here use continuous Killing jets and are independent of the Sobolev argument.

\section*{Funding}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\section*{AI use declaration}
The author used ChatGPT (OpenAI) to assist with literature searches, comparison with earlier proofs, development and revision of mathematical arguments, construction of examples, and preparation of the text and \LaTeX{} source. ChatGPT also assisted in writing SymPy scripts to check tensor contractions and the examples. The proofs in the text do not depend on these scripts. The author takes responsibility for the contents of this preprint.

\end{document}